\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\GSO}{\mathrm{GSO}}
\newcommand{\GSp}{\mathrm{GSp}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Res}{\operatorname{Res}}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\Nrd}{\operatorname{Nrd}}

\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\title{A graph criterion for simultaneous rational models\\of geometric monodromy representations}
\author{An Ju}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct families of pure weight-two rational compatible systems
whose common represented monodromy models obey a graph connectivity
test. The individual systems and their joint image have the same
connected abstract monodromy group, with a common rational form.
Nevertheless the existence of a single represented form for a sum
can depend on every summand. For any finite simple graph with two
nonadjacent terminals we attach one system to each edge. Over a
coefficient number field $E$, a nonempty sum with repetitions has
a common represented $E$-model at all finite places if and only if
$[E:\Q]$ is even or the edges of odd multiplicity do not connect the
terminals. In particular there are arbitrarily large families for
which every proper subfamily works over $\Q$ but the full sum fails,
even without markings. The obstructions survive finite extension
of the Galois ground field.
\end{abstract}

\section{Statement and scope}

Let $K$ be a number field. We use semisimple systems of continuous
$\Q_\ell$-representations of $G_K$ for all rational primes $\ell$.
Rational compatibility here means that outside a fixed finite set
and the places above $\ell$, the systems are unramified with
geometric Frobenius characteristic polynomials over $\Q$ independent
of $\ell$. We require the representations to be geometric (in
particular de Rham at the places above $\ell$).
Write $G_\ell(R)$ for the Zariski closure of the image on $R_\ell$,
with its tautological representation.

\begin{definition}
A common represented model over a number field $E$ is a reductive
group $H/E$ with a faithful $E$-representation $W$ such that
$(H,W)_{E_\lambda}$ is isomorphic to
$(G_\ell(R),R_\ell)_{E_\lambda}$ at every finite $\lambda\mid\ell$
of $E$. The group isomorphism and linear identification can depend
on $\lambda$. No labels need be preserved.
\end{definition}

This is a model of algebraic groups with representations, not an
$E$-valued Galois homomorphism. The coefficient extension $E/\Q$
is independent of extensions of the field $K$ on which the Galois
representations are defined.

\begin{theorem}\label{graph}
Let $\Gamma$ be a finite simple graph with vertices $q,t,1,\dots,m$,
$m\ge1$, at least one edge, and no edge $qt$. There exist a number
field $K$ and a pure weight-two rational compatible system $R_e$
over $K$ for each edge, with the following properties.
\begin{enumerate}
\item All systems are geometric. Their individual and joint
monodromy groups are connected and obtained by faithful
representations of the same local groups $H_{\Q_\ell}$,
for one connected reductive group $H/\Q$.
\item For nonnegative integers $a_e$, $N=\sum_e a_e>0$, put
\[
 R(a)=\bigoplus_e R_e^{\oplus a_e},\qquad
 \Gamma_a=\bigl(V(\Gamma),\{e:a_e\text{ odd}\}\bigr).
\]
For every coefficient number field $E$, $R(a)$ has a common
represented model over $E$ if and only if
\[
 [E:\Q]\text{ is even}\quad\text{or}\quad
 q\text{ and }t\text{ are disconnected in }\Gamma_a .
\]
\item The same statements hold on restriction to any finite
extension of $K$.
\end{enumerate}
\end{theorem}

\begin{corollary}
For each $n\ge2$ there are $n$ individually representable systems
such that every nonempty proper subfamily has a common represented
direct sum over $\Q$, but their full direct sum has none. There is
no universal bound on the number of rows one needs to test.
\end{corollary}
\begin{proof}
Take a path of length $n$ from $q$ to $t$, with multiplicities
one on the chosen subfamily and zero elsewhere.
\end{proof}

The theorem concerns one representation of the \emph{aggregate}
group, not a list permitting a separate identification of the
group for each summand at the same place. It does not require
that multiplicity spaces be individually labelled.

\paragraph{Relation to previous work.}
Long \cite{long} constructs a connected compatible system admitting
an abstract common group but not a common rational represented
model, with an obstruction depending on the parity of multiplicity
times coefficient degree. We use the quaternionic source and the
idea of taking a local half from that work. Singh \cite[Theorem and Sections 4, 6]{singh} also gives a rank-sixteen
weight-one example with a parity obstruction over $\Q$. That work
uses a local half and an intrinsic central simple algebra surviving
unmarked comparisons. We claim neither a first single-system
counterexample nor priority for these methods. Our question is different:
can many individually representable systems with the same full
local group be represented together? We use a family of independent
real multiplication factors to prescribe the entire pattern of
odd-edge constraints. The construction does not require a
reciprocity conjecture. We do not assert an example for absolutely
irreducible systems, whole cohomology, or a fixed rational
motivic projector.

\section{A common geometric source}\label{sources}

Put $D=(-1,-1)_\Q$, the quaternion algebra ramified at $2$ and
infinity, and $F=\Q(\sqrt5)$. The prime $2$ is inert in $F$, so
$D_F=D\otimes_\Q F$ splits at every finite place of $F$ and is
quaternionic at both real places. We use the classical local invariant
formula under restriction and the Brauer local-global theorem
\cite{abhn}. Write $\mu=\Q_\ell(-1)$, of weight two.
All first cohomology spaces below are taken in degree one with
$\Q_\ell$-coefficients, or in their rational Betti versions when
defining the ambient groups.

\subsection{The two terminals}

By Cantoral-Farf\'an, Lombardo and Voight
\cite[Theorem 1.2.4]{cflv}, choose a genus-six Jacobian $A$ from
their family. For $V=H^1(A)$ the geometric endomorphism algebra is
$D$ (we identify its opposite by quaternion conjugation), and the
connectedness field is $k=\Q(\zeta_8)$, containing the endomorphism
field. With the polarization on $V$ set
\[
 C_A=Z_{\GSp(V)}(D)^\circ,\qquad
 \A=\End_D(V)\simeq M_3(D^{\op}).
\]
Indeed Rosati is quaternion conjugation, also seen from the
polarization-preserving quaternion generators in the family.
Over an algebraic closure the alternating form on $V$ factors
as a symmetric form on a space $S$ of dimension six times the
alternating form on the two-dimensional multiplicity space.
Thus $C_A$ is a form of $\GSO_6$ and $V$ is two copies of its
vector representation $S$ geometrically. The Mumford--Tate
assertion and dimension in \cite[Theorem 1.2.4]{cflv} give
exactly $(C_A)_{\Q_\ell}$ over $k$, since monodromy lies in this
connected centralizer. The associative algebra generated by
the derived Lie algebra on $V$ is $\A$: this follows after
scalar extension by irreducibility on $S$ and then by descent.

For $T$ take $H^1$ of the elliptic curve $y^2=x^3-x+1$.
Its $j$-invariant $-6912/23$ is not an algebraic integer, so it
has no complex multiplication. By Serre's open image theorem
\cite{serre} its group is $\GL_2$. Both multipliers are $\mu$.
Their joint group over $k$ is $C_A\times_{\Gm}\GL_2$.
Indeed on the identity component the two derived Lie projections
are onto the nonisomorphic simple Lie algebras of types $D_3$
and $A_1$; the Lie algebra version of Goursat's lemma gives their
product. The multiplier has infinite image. The fibre product
is connected, as seen geometrically by multiplying the derived
factors by a common scalar, and contains the entire image.

\subsection{Independent real multiplication factors}

\begin{lemma}\label{pool}
After a finite extension $K/k$, there exist $m$ abelian surfaces
with $F$-action, with first cohomologies $P_i$, such that the
joint monodromy of $V,T,P_1,\dots,P_m$ at \emph{every} $\ell$
is the base change of
\[
 J=C_A\times_{\Gm}\GL_2\times_{\Gm}\prod_{i=1}^m{}' C_i,
 \qquad
 C_i=\{b\in\Res_{F/\Q}\GL_2:\det_F b\in\Gm\}.
\]
Here the prime means that all factors have one common multiplier,
and $\Gm$ in the determinant condition is embedded diagonally.
Geometrically $P_i=U_i^+\oplus U_i^-$, the standards for the two
embeddings of $F$.
\end{lemma}

\begin{proof}
Use the fine Hilbert--Blumenthal scheme with fixed polarization
ideal $\mathcal O_F$ and sufficiently small level, for example
the level ideal $(7)$ in \cite[\S\S1--2, Theorem 4.1]{dt}.
In characteristic zero this is smooth, geometrically connected
and carries the universal abelian scheme. Take the $m$-fold
product $X$ over $k$ and the product abelian scheme of the
$m$ universal pullbacks together with the two constant terminal
varieties.

For each variable factor the geometric monodromy contains a
Zariski-dense subgroup of $\Res_{F/\Q}\SL_2$ after extension to
$\Q_\ell$. Indeed the complex uniformization and universal lattice
in \cite[\S2, formula (1) and Proposition 2.7]{dt} give a congruence
group acting by the standard representation up to duality.
Its upper and lower unipotents contain parameters in full
fractional-ideal lattices, Zariski dense in the corresponding
restrictions of scalars of the additive group: in a rational
basis a full lattice is a Zariski-dense grid. The two root groups
generate the claimed group. Use comparison with the geometric
\'etale fundamental group and the independent loops of the
product. These geometric groups act trivially on the constants.

The polarization and Rosati-fixed $F$-action put the arithmetic
image inside $J$. Indeed the alternating pairing is the trace of
an $F$-alternating pairing by nondegeneracy of the trace pairing;
testing after multiplication by elements of $F$ gives the same
scalar multiplier on the $F$-valued form, hence the prescribed
determinant. The projection onto the terminal group is onto for
the generic algebraic closure, since $\pi_1(X)\to G_k$ is onto.
Its kernel contains the full product of the variable derived
factors just computed, the entire possible kernel in $J$.
This proves the generic assertion at every prime.

For precision, one closed point suffices simultaneously. At one
prime the compact image $C$ of $\pi_1(X)$ on the product Tate
module has an open normal finitely generated pro-$\ell$ subgroup
$U$ by compact $\ell$-adic Lie theory. A closed subgroup surjecting
onto $C/\Phi(U)$ equals $C$: intersect with $U$ and use its
Frattini quotient. The quotient is finite. For its connected
finite \'etale Galois cover choose a closed point of $X$ with
connected fibre by Hilbert irreducibility. Explicitly, restrict
to an affine open, use Noether normalization, and shrink the
affine-space base so the composite cover is finite \'etale.
Hilbert irreducibility gives a rational point of this affine
base with connected fibre upstairs and therefore connected
fibre on $X$ as well. The latter is one closed point of $X$;
we do not need a $k$-rational Hilbert modular point.

At this point the specialized compact image at the chosen prime
is full. Hui \cite[Theorem 1.4]{hui} for the \emph{product abelian
scheme} gives equality of specialized and generic Lie algebras
at all primes at the same point. This uses the unconditional
specialization theorem, not a conjecture on Mumford--Tate groups.
Equality of Lie algebras gives an open subgroup of the generic
compact image, hence the same connected algebraic closure.
The generic group $J$ is connected by the same common-scalar
argument as before. The residue field of the point is the desired
$K$.
\end{proof}

\section{The edge systems}

For each $i$ label the two summands of $P_i$ by the same two
embeddings of $F$. Define
\[
 \cL=(V\otimes T)\oplus
     \bigoplus_{i=1}^m(P_i\otimes T)^{\oplus2}\oplus\mu,
 \qquad R_e=\cL\oplus Y_e .
\]
The additional term depends on the edge:
\begin{align*}
 Y_{ti}&=P_i\otimes T,\\
 Y_{ij}&=P_i\otimes_{F\otimes\Q_\ell}P_j,\\
 Y_{qi}&=\text{one of two isomorphic halves of }V\otimes P_i .
\end{align*}
The middle expression is viewed over $\Q_\ell$; it is cut out
in the ordinary tensor by the idempotent for the multiplication
factor $F\otimes_\Q F\to F$. For the last expression the commuting
algebra contains
$D\otimes_\Q(F\otimes\Q_\ell)\simeq M_2(F\otimes\Q_\ell)$.
Take a matrix idempotent of rank one on each field factor. The
two diagonal idempotents give isomorphic subrepresentations by
the matrix units. Thus the geometric terms on edges $ij$ and $qi$
are respectively
\[
 \bigoplus_{\epsilon=\pm}U_i^\epsilon\otimes U_j^\epsilon ,
 \qquad
 \bigoplus_{\epsilon=\pm}S\otimes U_i^\epsilon .
\]
No single rational projector for $Y_{qi}$ is assumed.

\begin{lemma}
These are rational compatible systems of pure weight two. The
common kernel on $J_{\Q_\ell}$ of any nonempty sum, already the
kernel of $\cL$, is the diagonal $\mu_2$.
\end{lemma}
\begin{proof}
Semisimplicity follows from reductivity. The cohomologies are
geometric, and tensor products and direct summands preserve the
relevant local conditions. Purity follows from the weight-one
cohomologies and the Tate summand.

For the local half the good polynomial is the unique monic square
root of the polynomial of the full tensor, hence rational and
independent of $\ell$ by coefficient comparison. For $Y_{ij}$,
expand the rational idempotent as a sum of elementary endomorphism
tensors. The trace of each Frobenius power on its image is the
corresponding sum of products of traces on $P_i,P_j$ with endomorphisms
inserted. Each such trace is rational and independent of $\ell$:
specialize the endomorphism at good reduction, clear denominators,
and apply the characteristic polynomial theorem for endomorphisms
of abelian varieties to its composition with the Frobenius power
\cite[\S19]{mumford}. Here geometric Frobenius on first cohomology
corresponds to pullback by the finite-field Frobenius endomorphism.
One may discard finitely many places for all the chosen data.
Newton identities give the required polynomials. Their roots are
algebraic integers as roots for the ambient geometric tensors,
so the rational characteristic polynomials are even integral.

For the kernel work geometrically. The Tate term enforces multiplier
one. The identity on $V\otimes T$ forces both actions to be inverse
scalars, hence equal signs; the other terms force precisely that
same sign on all the remaining factors. Conversely the diagonal
signs act trivially on every tensor. This proves the assertion.
\end{proof}

In particular $H=J/\mu_2$ supplies the common abstract form. Every
nonempty sum is faithful on the local quotient. Since the group
before taking its image is connected, every finite base extension
retains the same closures. The system $R_e$ is not asserted to
contain every individual absolute constituent over $\Q_\ell$.

\section{Constructing the represented models}

Put $F_E=F\otimes_\Q E$, interpreting all statements about this
algebra separately on its field factors. Choose quaternion algebras
$\B_i$ over $F_E$ and $\mathcal C$ over $E$, split at every finite
place of their respective centres. In $J_E$ replace the $T$ factor by
$\mathcal C^\times$ with reduced norm, and the $i$-th factor by
\[
 \{b\in\Res_{F_E/E}\B_i^\times:\Nrd(b)\in\Gm\},
\]
again with common scalar multiplier. Keep $C_A$ unchanged. Call this
group $J'$. It becomes the original group at all finite places,
and over the algebraic closure has exactly the same tensor labels.

\begin{lemma}\label{module}
For the vector labels $S,T,U_i$ use the algebras
$\A_E,\mathcal C,\B_i$, respectively. On an edge take the tensor of
the two endpoint algebras, extended to $F_E$ for an edge involving
an RM vertex and taken over $E$ for $qt$. If the index of this tensor
on each field factor divides $b$, the corresponding edge term with
absolute multiplicity $b$ is defined on $J'$ over $E$.
\end{lemma}
\begin{proof}
The factors act through the displayed algebras of units; for $S$
use $C_A\subset\A^\times$. A central simple algebra of degree $d$
and index $s$ has a simple left module whose scalar extension is
$s$ copies of the standard $d$-dimensional module. Apply this to
the tensor algebra, taking $b/s$ copies, and for $F_E$ restrict
scalars to $E$. This gives exactly the desired absolute tensors
with matching embeddings. The diagonal signs are trivial.
At the chosen finite splittings the resulting representations agree
with the prescribed ones: they have the same absolute multiplicities.
Indeed two representations over an infinite field isomorphic after
scalar extension are isomorphic over the field, since invertibility
is a nonempty open condition in the linear space of intertwiners.
\end{proof}

All these tensor classes have exponent at most two and hence index
at most two by the number-field index theorem. The term $V\otimes T$
has geometric multiplicity two on $S\otimes T$; the other nontrivial
derived labels of $\cL$ likewise have even multiplicity. Thus all
copies of $\cL$ are defined, using the common multiplier for $\mu$.
It suffices that the tensor algebras for odd edges split.

If $[E:\Q]$ is even, $E$ has an even number of real places. Choose
$\mathcal C$ ramified precisely at all its real places and nowhere
else. Take $\B_i=D\otimes_\Q F_E$ for every $i$. These algebras and
$\mathcal C_{F_E}$ have the same class on each field factor: split at
all finite places and quaternionic at each real place. This is also
the class of $\A_{F_E}$. Every edge tensor therefore splits. We have
not assumed that $\A_E$ splits at the finite places of $E$.

If $q,t$ are disconnected in $\Gamma_a$, take $\mathcal C$ split.
For vertices $i$ in the component of $q$ take $\B_i=D\otimes_\Q F_E$;
take the other $\B_i$ split. On odd edges the two endpoint classes
over $F_E$ coincide. Lemma~\ref{module} supplies all edge terms,
including the even ones. In both constructions the resulting
representation of $J'/\mu_2$ is faithful by the geometric kernel
calculation. This proves the positive direction of Theorem~\ref{graph}.

\section{The obstruction without markings}

Assume now that $[E:\Q]$ is odd and that $q$ and $t$ are connected
in $\Gamma_a$. Suppose a common represented $E$-model exists.
We use the derived Lie algebra, so quotients by diagonal signs do
not affect the argument. Over an algebraic closure the only
non-$A_1$ simple ideal has type $D_3=A_3$. The nontrivial absolute
constituents on the derived algebra have the following multiplicities,
putting $a_e=0$ on absent edges:
\[
\begin{array}{c|c}
 \text{constituent} &\text{multiplicity}\\ \hline
 S\otimes T & 2N\\
 S\otimes U_i^\epsilon & a_{qi}\\
 T\otimes U_i^\epsilon & 2N+a_{ti}\\
 U_i^\epsilon\otimes U_j^\epsilon\quad(i<j)&a_{ij}.
\end{array}
\]
These are disjoint supports. The only neighbour of the large ideal
with multiplicity $2N$ is the $T$ ideal, since $a_{qi}\le N$.
Thus these two ideals are intrinsic in the unmarked representation
and defined over $E$; every local comparison identifies them as
specified. The action on the remaining $2m$ simple ideals is a
finite Galois permutation action. At every finite place split in
$EF/E$ the local permutation is trivial. Chebotarev applied to the
compositum of $EF$ and the splitting field of this action implies
that the action factors through $\Gal(EF/E)$. In detail, every
element trivial on $EF$ has a conjugate occurring as a Frobenius at
such a split place, so acts trivially. Since $F$ is real quadratic,
all the simple ideals are individually defined at each real place.
This step does not require fixing a common ordering of the $m$ pairs
at the finite places.

\begin{lemma}\label{bits}
For a simple ideal $\mathfrak s$ defined over the field in question,
restrict to its active subspace $\mathfrak s W$, the span of its
action on the putative representation $W$. The unital associative
algebra it generates there is central simple, of degree six at the
large ideal and two at every small ideal. At a real place give the
ideal bit zero or one according as this algebra is split or
quaternionic. Two ideals joined by an odd-multiplicity constituent
have the same bit.
\end{lemma}
\begin{proof}
After scalar extension the active space consists of copies of just
one simple module for this ideal, the vector or standard module.
The generated algebra becomes the full matrix algebra acting
identically on these copies, by the density theorem. Formation of
the span of products commutes with scalar extension, which proves
the first assertion.

At a real place take the subspace active for both endpoints, namely
$\mathfrak s_1\mathfrak s_2 W$. On this subspace the two algebras
act unitally and commute. Its scalar extension consists of precisely
the tensor on that support with its indicated multiplicity $b$.
If the bits differ, the tensor algebra has index two over the reals,
so a module for it has real dimension divisible by twice the product
of the two degrees. The dimension here is $b$ times that product,
contradicting odd $b$.
\end{proof}

On the absolute support graph the path from $q$ to $t$ lifts to a
path of odd-multiplicity constituents: choose the same sign throughout
the RM vertices. This path exists after forgetting all labels,
since one geometric identification transports the whole graph and
its two intrinsic terminals. At every real place Lemma~\ref{bits}
forces the terminal bits to agree.

But the two globally defined terminal algebras have prescribed finite
classes: the large ideal yields $[\A_E]=[D_E]$ locally and the $T$
ideal yields zero. Indeed at any finite place one may restrict the
generated algebra to the corresponding endpoint action in the
$V\otimes T$ term of the given local model. This restriction is
faithful by simplicity, and its image is exactly the vector
envelope or the split two-by-two algebra. The difference of the
sums of finite invariants is therefore
\[
 \sum_{v\mid 2}\frac{[E_v:\Q_2]}{2}
 =\frac{[E:\Q]}{2}\ne0\qquad\text{in }\Q/\mathbf Z.
\]
By Brauer reciprocity the sums at the real places must differ as
well. This contradicts equality at every real place and proves
Theorem~\ref{graph}. \hfill$\square$

\section{A three-edge test}

For the path $q,1,2,t$ the three extra constituents are the local
half of $V\otimes P_1$, the equal-embedding part of $P_1\otimes P_2$,
and $P_2\otimes T$. Over $\Q$ any two of the three systems have a
common represented sum. All three together do not. Repeating the
middle system once more restores a model, because that edge no longer
imposes an equality of real bits. This describes the aggregate
representation, not a rational splitting into named copies.
The graph criterion supplies the same distinction for arbitrary
finite paths and graphs, with the same weight throughout.

\section*{Research direction and use of generative AI}
An Ju set the research direction and selected the problem area.
OpenAI's ChatGPT and Codex tools were used extensively for literature
searches, formulation of the results, development of proofs,
drafting, and revision. The mathematical arguments and text were
generated primarily by AI. Separate AI-assisted checks are not
human peer review or formal proof verification.

\end{document}